\let\JZKernelLabel\label
\documentclass[aps,pra,11pt,notitlepage,tightenlines,nofootinbib,superscriptaddress]{revtex4-2}
\IfFormatAtLeastTF{2023-06-01}{\let\label\JZKernelLabel}{}
\usepackage{newpxtext,newpxmath}

\usepackage{amsthm,amssymb,amsmath,mathtools}
\usepackage[cal=boondox]{mathalfa}
\usepackage[shrink=25,stretch=20]{microtype}
\usepackage{graphicx,booktabs,ragged2e,xcolor}
\definecolor{PaperTeal}{RGB}{0,110,110}
\usepackage[backref=page,colorlinks=true,linkcolor=PaperTeal,
            citecolor=PaperTeal,urlcolor=PaperTeal]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\makeatletter
\AtBeginDocument{%
  \long\def\@makecaption#1#2{%
    \par\vskip\abovecaptionskip
    \begingroup\normalfont\normalsize\justifying
    \noindent #1: #2\par\endgroup
    \vskip\belowcaptionskip}}
\makeatother

\makeatletter
\let\auto@bib@innerbib\@empty
\def\NAT@cmprs{\z@}
\makeatother

\hypersetup{pdfencoding=auto,
  pdftitle={Entanglement cost is extensively nonadditive},
  pdfauthor={Jinzhao Wang},
  pdfsubject={Nearly maximal savings in exact joint preparation and increases of entanglement cost under local measurements}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\EF}{E_{\mathrm F}}
\newcommand{\EC}{E_{\mathrm C}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\proj}[1]{\lvert #1\rangle\!\langle #1\rvert}
\newcommand{\FF}{\mathbb F}
\newcommand{\Ezero}{E_{\mathrm C}^{0}}
\newcommand{\Eone}{E_{\mathrm C}^{(1),0}}
\DeclareMathOperator{\SN}{SN}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:\nolinkurl{#1}}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{\mbox{Hexagon \nolinkurl{#1}}}}
\AddToHook{env/thebibliography/before}{\interfootnotelinepenalty=10000}
\begin{document}
\title{Entanglement cost is extensively nonadditive}
\author{Jinzhao Wang}
\email{wang.jinzhao226@gmail.com}
\affiliation{Zyphra, San Francisco, CA 94105, USA}
\begin{abstract}
The entanglement cost of a state is the asymptotic number of Bell
pairs needed per copy to prepare it by local operations and classical
communication. We show that preparing two states together can save
almost the entire entanglement cost of the less expensive state.
In our examples both costs grow linearly with the number of qubits.
With classical communication in one direction, a single copy of
the product can be prepared exactly for less than \(6+\log_2 3\)
ebits above the larger asymptotic cost. This gives nearly maximal
savings even at zero error. With vanishing error, the excess can
tend to zero while both costs diverge. We also construct states for which
reading a local classical bit increases the cost in both outcomes.
The increase can grow without bound even as a noisy measurement
leaves both conditional states arbitrarily close to the input in trace distance.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}

The entanglement cost \(\EC(\rho)\) of a bipartite state \(\rho\)
is the optimal rate, in Bell pairs per copy, for preparing \(\rho\)
by local operations and classical communication (LOCC). Each Bell
pair is a maximally entangled pair of qubits and supplies one ebit.
A rate \(R\) is achievable if Alice and Bob can use \(\lceil nR\rceil\)
Bell pairs to prepare a state whose trace distance from
\(\rho^{\otimes n}\) tends to zero as \(n\to\infty\). We take
\(\EC(\rho)\) to be the infimum of these rates. Trace distance is
half the trace norm of the difference of two states.

Suppose Alice and Bob wish to prepare two different states,
\(\rho\) and \(\sigma\). Preparing them separately costs
\(\EC(\rho)+\EC(\sigma)\) ebits per copy of the product. As Hwang and
Matsumoto~\cite{hm} observed, a joint protocol might use fewer Bell
pairs. How much can it save? Since either state can be recovered
from the product by discarding the other, the joint cost satisfies
\[
 \max\{\EC(\rho),\EC(\sigma)\}\le\EC(\rho\otimes\sigma)
 \le\EC(\rho)+\EC(\sigma).
\]
Additivity would mean equality on the right for every pair.
We show that the joint cost can come arbitrarily close to the
left-hand side even as both individual costs tend to infinity.

We work in finite dimensions and denote Alice's and Bob's systems
by \(A\) and \(B\), respectively. Logarithms are to base two unless
written \(\ln\).

For a pure state the cost is the von Neumann entropy \(S\) of
either marginal~\cite{bbps}. The minimum average of this entropy
over pure-state decompositions of \(\rho\) is the entanglement of
formation \(\EF(\rho)\)~\cite{bdsw}. Hayden, Horodecki and
Terhal~\cite[Theorem~1 and Sect.~III]{hht} showed that the cost is
the limiting entanglement of formation per copy,
\begin{equation}\label{eq:cost}
 \EC(\rho)=\lim_{n\to\infty}\frac{\EF(\rho^{\otimes n})}{n},
 \qquad
 \EF(\rho)=\min_{\rho=\sum_j p_j\proj{\psi_j}}
          \sum_j p_j S\big(\Tr_B\proj{\psi_j}\big).
\end{equation}
Here the minimum runs over finite ensembles of pure states
\(\ket{\psi_j}\) with probabilities \(p_j\), and \(\Tr_B\) denotes
the partial trace over \(B\). Product ensembles give subadditivity
of \(\EF\), so the limit is an infimum. In particular,
\(\EC(\rho^{\otimes n})=n\EC(\rho)\) for every positive integer \(n\).
For an infinite-dimensional extension see~\cite{ykhl}.

For different states \(\EF\) can be strictly subadditive~\cite{shor,hastings},
but the limit in~\eqref{eq:cost} can lower the individual costs as well.

We prove a stronger statement than nonadditivity of \(\EC\).
The one-shot exact cost \(\Eone(\gamma)\) is the least number of whole
Bell pairs needed to prepare \(\gamma\) exactly by LOCC. Repeating the
protocol gives \(\EC(\gamma)\le\Eone(\gamma)\). Even with one-way LOCC,
preparing a single copy of the product exactly can cost substantially
less than the sum of the individual asymptotic costs.

We call a projection divided by its rank a normalized projection.

\begin{theorem}[Nearly maximal saving]\label{thm:main}
For every even \(b\ge6\) there are normalized projections
\(\rho_b,\sigma_b\) of rank \(2^{5b}\) on \(O(b)\) qubits.
Both separate costs grow linearly in \(b\), and
\begin{equation}\label{eq:main}
 0\le \Eone(\rho_b\otimes\sigma_b)-\EC(\sigma_b)<6+\log 3<7.585 .
\end{equation}
The upper bound holds even for one-way LOCC, with communication
only from Alice to Bob. In particular,
\begin{equation}\label{eq:fraction}
 \lim_{b\to\infty}
 \frac{\EC(\rho_b)+\EC(\sigma_b)-\Eone(\rho_b\otimes\sigma_b)}
      {\min\{\EC(\rho_b),\EC(\sigma_b)\}}=1 .
\end{equation}
\end{theorem}

We evaluate the costs at fixed \(b\). As \(b\) grows through even
integers, the fraction of the smaller cost saved by exact joint
preparation tends to one.

Both constructions start from a pair of quantum channels. We realize
each channel by an isometry that gives Alice the output and Bob the
environment. On a maximally mixed input, they share a state whose
cost we can bound using the channel's classical capacity, the supremum
of reliable communication rates in bits per use. By Lemma~\ref{lem:orbit},
the cost is at least the entropy of Alice's output minus this capacity.

For joint preparation we use the Bell encoding of~\cite{wang}.
A Bell basis is an orthonormal basis of maximally entangled vectors.
Its uniform mixture is a product of maximally mixed states. Applying
the two isometries to the two halves of each Bell vector therefore
gives a pure-state decomposition of the desired product.

The Schmidt rank of a pure state is the rank of either marginal.
Here Alice's marginal is the joint channel output on the Bell vector.
If every such output has rank at most \(D\), Alice can sample a vector
from the decomposition, prepare it locally and teleport Bob's share
using \(\lceil\log D\rceil\) Bell pairs~\cite{teleport}.

In Theorem~\ref{thm:main} the first channel retains one of eight
subsystems at random. Uncertainty in the eigenbases of the three Pauli
matrices forces a large mean output entropy even for inputs entangled
across uses. This gives the linear lower bound on \(\EC(\rho_b)\).

The second channel adds Pauli noise. Its classical capacity is below
\(\log 3\), and Alice's marginal of \(\sigma_b\) is maximally mixed
in dimension \(d=2^{10b+24}\). Thus \(\EC(\sigma_b)>\log d-\log 3\).
On a Bell input only errors on the retained subsystem affect the
joint output rank. We choose the noise so that this rank is at most
\(2^6d\). The product therefore costs at most \(\log d+6\) Bell pairs
to prepare exactly. These two estimates give the constant
\(6+\log 3\) in~\eqref{eq:main}.

We prove Theorem~\ref{thm:main} by the probabilistic method.
Theorem~\ref{thm:joint} gives an explicit construction with a weaker
bound on the saving. The constant in \(O_p(m)\) may depend on the prime \(p\).

\begin{theorem}[Explicit joint preparation]\label{thm:joint}
Fix a prime \(p\) with \(\ln p\ge336\). For every sufficiently large
even \(m\) there are explicit normalized projections \(\rho,\sigma\)
on \(O_p(m)\) qubits such that
\begin{equation}\label{eq:joint}
 \EC(\rho\otimes\sigma)\le\EF(\rho\otimes\sigma)
 \le \Eone(\rho\otimes\sigma)\le\EC(\rho)+\EC(\sigma)-\frac{m}{2p}.
\end{equation}
A one-way LOCC protocol achieves this saving.
\end{theorem}

We evaluate the costs at fixed \(p,m\). Theorem~\ref{thm:joint}
uses a modification of the channels in~\cite{wang}. The first channel
protects a random set of coordinates from noise. We choose this set
uniformly among sets of a fixed size. The change in classical capacity
is at most \(O(\sqrt m\log p)\), which is sublinear in \(m\) at fixed \(p\).

Fixing the size of the set also makes the joint output on each Bell
vector a normalized projection. Thus each pure state in the resulting
decomposition has equal nonzero Schmidt coefficients. Its entropy of
entanglement is the logarithm of its Schmidt rank, so rounding this
entropy up to an integer gives its exact cost in Bell pairs. The
saving in~\eqref{eq:joint} remains linear in \(m\) even after rounding.

The same preparation argument gives a formula for the one-shot exact
cost of any state.
The Schmidt number \(\SN(\gamma)\) is the least \(r\) such that
\(\gamma\) admits a decomposition into pure states of Schmidt rank
at most \(r\)~\cite{th}. If one allows a maximally entangled resource
of arbitrary rank, the one-shot exact cost is
\(\log\SN(\gamma)\)~\cite{bd,yue}. Counting whole Bell pairs gives
\[
 \Eone(\gamma)=\left\lceil\log_2\SN(\gamma)\right\rceil .
\]
Indeed, LOCC cannot increase the Schmidt number~\cite[Proposition~1]{th}.
Conversely, the teleportation protocol above applies to any such
decomposition, since Bob's marginal has support of dimension at most \(r\)
for each pure state.

The asymptotic zero-error cost is
\(\Ezero(\gamma)=\lim_{n\to\infty}\Eone(\gamma^{\otimes n})/n\).
The limit exists by subadditivity. Rounding costs less than \(1/n\)
ebit per copy. Since \(\EC(\gamma)\le\Ezero(\gamma)\le\Eone(\gamma)\),
the saving in~\eqref{eq:joint} is at least \(m/(2p)\) for either
asymptotic cost.

Nonadditivity also has a consequence for local measurements.
Suppose Alice holds a classical bit \(F\), called a flag, recording which
of two states \(\omega_0,\omega_1\) she shares with Bob. If Alice
reads the flag and ignores the outcome, the state is unchanged.
How does the cost change when she learns the outcome?

An entanglement measure is monotone on average if the mean over
the outcomes of a local measurement never exceeds its initial
value~\cite{vidal}. Using the characterization of monotonicity by
local flags~\cite{hor} and convexity of \(\EC\)~\cite{dhr},
Brand\~ao et al.~\cite{bhpv} proved that \(\EC\) is monotone on
average if and only if it is additive on all pairs of states.
We show that the cost can increase by an extensive amount in
\emph{every} outcome.

\begin{theorem}[Reading a local bit]\label{thm:bit}
For \(p,m\) as in Theorem~\ref{thm:joint}, there exist states
\(\omega_0,\omega_1\) on \(AB\) such that the flagged state
\[
 \Omega=\Omega(\omega_0,\omega_1)=\tfrac12\proj{0}_F\otimes\omega_0+
                           \tfrac12\proj{1}_F\otimes\omega_1
\]
acts on \(O_p(m)\) qubits. With Alice holding \(FA\) and Bob holding
\(B\), we have
\begin{equation}\label{eq:bit}
 \min_{i=0,1}\EC(\omega_i)-\EC(\Omega)\ge \frac{m}{4p}.
\end{equation}
The two conditional costs can be made equal. Alternatively, one can
obtain \(\omega_0,\omega_1\) by appending Bell pairs to one of the
states in Theorem~\ref{thm:joint} and local pure ancillas to the other.
The number of Bell pairs is computable from \(p,m\) alone.
\end{theorem}

For a fair flag, the identity of Brand\~ao et al.~\cite{bhpv} gives
\(\EC(\Omega)=\tfrac12\EC(\omega_0\otimes\omega_1)\). Hence reading
the flag raises the cost on average by half the saving on the product.
Theorem~\ref{thm:bit} shows how to make the two increases equal.

In Theorem~\ref{thm:weak} Alice observes a fair bit through a noisy
channel. The cost rises whenever the outcome changes the probability
that the bit is one. Alice can also read a bit in stages and prescribe
the increase at each step, regardless of earlier outcomes
(Theorem~\ref{thm:path}).

The cost can also drop sharply when a single qubit is discarded,
a phenomenon known as entanglement locking~\cite{lock}.
In Appendix~\ref{app:binary}.2 we show that measuring a three-qubit
register of \(\rho_b\) leaves a product state in every outcome.

\paragraph*{Related results.}
For two qubits the cost is known for mixtures of two Bell
states~\cite{vdc} and for all states diagonal in a Bell basis~\cite{fang}. Tang et al.~\cite[Theorem~4.1]{tang}
proved that if the kernel of a two-qubit state contains a product
vector, then \(\EF\) is additive on its tensor product with any other
state. Lin~\cite{lin} and Dong et al.~\cite{dong} report the same
conclusion for all two-qubit states. Such a result would imply
additivity of \(\EC\) whenever one factor is a two-qubit state, by
applying it one copy at a time in~\eqref{eq:cost}.

For each \(n\) there exists a state of Schmidt number two whose
\(n\)-fold tensor power still has Schmidt number two~\cite{yue}.
For either asymptotic cost, taking tensor powers multiplies both
the saving and the smaller cost by the same factor. Any positive
saving can thus be made extensive. Theorem~\ref{thm:main} also makes
the fraction saved arbitrarily close to one.
For one-shot costs at finite error see~\cite{bd,tfg}. For exact costs
under operations preserving positivity of the partial transpose
see~\cite{lmr,msl}.

\paragraph*{Outline.}
In Section~\ref{sec:preparation} we relate entanglement cost to channel
capacity and prove Theorems~\ref{thm:main} and~\ref{thm:joint}.
Section~\ref{sec:measurements} shows how a saving in joint preparation
can lead to an increase in cost in both outcomes of a local measurement.
We then consider noisy and successive measurements.
Appendix~\ref{app:binary} constructs the binary channels for
Theorem~\ref{thm:main} and bounds their individual capacities and
joint output rank on Bell inputs.

\section{Extensive nonadditivity}\label{sec:preparation}

\subsection{Capacity and cost}

Let \(V_T\) be a Stinespring isometry for a channel \(T\), so that
\(T(\gamma)=\Tr_B(V_T\gamma V_T^\dagger)\) for every input
\(\gamma\)~\cite{stinespring}. Alice holds the output \(A\) and Bob
the environment \(B\). We choose \(V_T\) to record any reported flag
coherently in both systems. For the maximally mixed input \(\pi_T\), set
\[
 \tau_T=V_T\pi_T V_T^\dagger,\qquad s(T)=S(T(\pi_T)).
\]
Thus \(\tau_T\) is the normalized projection onto the range of \(V_T\),
and \(s(T)\) is the entropy of Alice's marginal. For related bounds on
the cost of states supported on antisymmetric subspaces see~\cite{my,csw}.

The Holevo information of an input ensemble is the entropy of the
average output minus the mean of the output entropies. Its maximum
\(\chi(T)\) determines the classical capacity of \(T\), the supremum
of reliable communication rates in bits per use, through
\(C(T)=\sup_n\chi(T^{\otimes n})/n\)~\cite{sw,hsw}.

The difference \(\chi(T^{\otimes2})-2\chi(T)\) can be arbitrarily
large~\cite{wang1,cheng}. Related constructions use
permutations~\cite{lovitz,zhenperm}, estimates of minimum output
entropy~\cite{shou,zhenall,zhen} and error-correcting codes~\cite{wu}.
For entanglement cost we need bounds on \(\chi(T^{\otimes n})\)
for every \(n\), because the cost itself involves a limit over
tensor powers.

\begin{lemma}[Separate and joint preparation]\label{lem:orbit}
For every channel \(T\),
\[
 \EF(\tau_T)\ge s(T)-\chi(T),\qquad \EC(\tau_T)\ge s(T)-C(T).
\]
If \(T'\) is a second channel and \(T\otimes T'\) has output rank
at most \(D\) on each vector of some orthonormal input basis, then
\[
 \EF(\tau_T\otimes\tau_{T'})\le\log D,\qquad
 \Eone(\tau_T\otimes\tau_{T'})\le\lceil\log D\rceil .
\]
\end{lemma}
\begin{proof}
Each vector in a pure-state decomposition of \(\tau_T\) lies in
the range of \(V_T\). Applying \(V_T^\dagger\) gives an input
ensemble with average state \(\pi_T\). Each vector's entanglement
equals the corresponding output entropy~\cite[Sect.~7]{msw}
(see also~\cite[Theorem~12.30]{klw}). The mean entanglement is
therefore \(s(T)\) minus the Holevo information of the ensemble,
hence at least \(s(T)-\chi(T)\). Apply this bound to \(T^{\otimes n}\)
and use~\eqref{eq:cost} to obtain the bound on \(\EC\).

For the joint bounds, the uniform ensemble over the input basis
has average \(\pi_T\otimes\pi_{T'}\). Its image under \(V_T\otimes V_{T'}\)
decomposes \(\tau_T\otimes\tau_{T'}\) into vectors of Schmidt rank
at most \(D\). Alice can prepare each vector locally, teleport Bob's
share within its Schmidt support and send him the label for decoding.
\end{proof}

A symmetry of the channel often makes the two lower bounds equalities.
Suppose \(U\) is drawn from a finite ensemble of unitaries such that
\(\mathbb E_U U\gamma U^\dagger=\pi_T\) for every input \(\gamma\).
Suppose also that for each \(U\) there is an output unitary \(W_U\)
with \(T(U\gamma U^\dagger)=W_U T(\gamma)W_U^\dagger\).
Concavity then implies that \(T(\pi_T)\) has maximal output entropy.
Applying \(U\) to a pure input of minimum output entropy gives an
ensemble that attains \(\chi(T)\) and averages to \(\pi_T\).
Its image under \(V_T\) attains the lower bound on \(\EF\).

Independent choices of the unitaries give the same symmetry for
tensor products, including tensor powers. Consequently the saving
in \(\EC\) for two such channels is exactly
\(C(T\otimes T')-C(T)-C(T')\). If the joint cost is evaluated using
\(\EF\) and the individual costs using \(\EC\), the first term
becomes \(\chi(T\otimes T')\).

\subsection{Nearly maximal savings}

We choose the channels so that one state costs nearly as many ebits
as Alice holds qubits. Our aim is to prepare the product with only
a constant number of additional Bell pairs.

We use two channels with \(N=5b\) input qubits each. Their joint
input basis consists of the Bell vectors obtained by applying the
\(N\)-qubit Pauli operators, modulo phase, to one half of the standard
maximally entangled vector. Each channel reports a classical flag.
The first has distribution \(\mu\) with two entries \(1/4\) and six
entries \(1/12\). Write \(\mathrm H\) for Shannon entropy.

\begin{lemma}[Binary channels, proved in Appendix~\ref{app:binary}]\label{lem:binary}
For every even \(b\ge6\) there are channels \(P_b,Q_b\) on
\(N\)-qubit inputs with
\begin{equation}\label{eq:binary}
 \begin{aligned}
  s(P_b)&=3b/4+\mathrm H(\mu), & C(P_b)&\le 3b/4-b/1656,\\
  s(Q_b)&=2N+24,       & C(Q_b)&<\log 3 .
 \end{aligned}
\end{equation}
Their outputs fit in \(b+2\) and \(2N+24\) qubits and their
environments in \(9b/2+3\) and \(2N+48\) qubits, respectively.
On each vector of this Bell basis the output of \(P_b\otimes Q_b\)
has rank \(2^{2N+30}\), including both flags.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take \(\rho_b=\tau_{P_b}\), \(\sigma_b=\tau_{Q_b}\), each of
rank \(2^N\). Lemmas~\ref{lem:orbit} and~\ref{lem:binary} give
\begin{equation}\label{eq:separate}
 \EC(\rho_b)\ge b/1656+\mathrm H(\mu),\quad
 \EC(\sigma_b)>2N+24-\log 3,\quad \Eone(\rho_b\otimes\sigma_b)\le2N+30 .
\end{equation}
Discarding \(\rho_b\) gives the lower bound in~\eqref{eq:main}.
The last two inequalities in~\eqref{eq:separate} give the upper bound.
Since \(\Eone(\sigma_b)\ge2N+23\) by integrality, exact preparation
of the product costs at most seven more Bell pairs than exact
preparation of \(\sigma_b\) alone.

Teleporting Alice's share gives
\(\EC(\rho_b)\le b+2\) and \(\EC(\sigma_b)\le 2N+24\).
Together with~\eqref{eq:separate}, these bounds show that both costs
grow linearly and that \(\EC(\rho_b)<\EC(\sigma_b)\).
The saving is thus within a constant of the smaller cost, which
proves~\eqref{eq:fraction}.
\end{proof}

Since \(\EC\le\Ezero\le\Eone\), the same argument applies to
the asymptotic zero-error cost. Either asymptotic joint cost may
also replace \(\Eone\) in~\eqref{eq:fraction}.

One can obtain full-rank examples by independently replacing each
state with the maximally mixed state with probability \(b^{-4}\).
This local procedure preserves the joint upper bound. The logarithms
of the local dimensions are \(O(b)\), so Winter's continuity
bound~\cite[Corollary~4]{winter} limits the change in each ordinary
cost to \(O(b^{-1})\). Hence~\eqref{eq:fraction} still holds.

\subsection{Explicit Weyl construction}

The Weyl channels of~\cite[Definition~S1 and Sect.~S4.1]{wang}
apply random errors indexed by vectors in \(\FF_p^m\), where
\(\FF_p\) is the field with \(p\) elements. In the first channel
the error vanishes on a random set of coordinates, called the mask.
We fix its size to make the output rank on Bell inputs independent
of the mask.

Both channels have input dimension \(d\). For each flag of the
second channel there are \(k\) possible errors per coordinate.
In the first channel we replace independent inclusion with probability
\(\lambda\) by a uniform mask of size \(w\). We take
\[
 d=p^{m/2},\qquad k=\lfloor\sqrt p\rfloor,\qquad
 \lambda=\frac{p-k}{p+k^2-2k},\qquad w=\lceil m\lambda\rceil .
\]
To assign error labels to Weyl operators, we need a nonsingular
alternating matrix \(J\), meaning \(y^{\mathsf T}Jy=0\) for all \(y\)
and \(\ker J=0\). For even \(r>0\), let \(\mathcal J_r\) be the
set of all such \(r\times r\) matrices over \(\FF_p\) and set
\(\ell(r)=r|\mathcal J_r|\). Take \(m\) even with
\(m\ge\ell(p^2+1)^2\) and choose the largest even \(r\) for which
\(\ell(r)\le\sqrt m\). Form an \(m\times m\) block diagonal matrix
\(J\) by repeating the full list of matrices in \(\mathcal J_r\)
as many times as possible. Fill the remaining coordinates in pairs
with \(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
For each block we use a symplectic basis, in which the form is a
direct sum of these two-dimensional forms. The ordering of blocks
and choice of bases are as in~\cite[Sect.~S4.1]{wang}.

Given \(y\in\FF_p^m\), denote the coordinates of
\((J^{\mathsf T})^{-1}y\) in these bases by \((s_i,t_i)_{i=1}^{m/2}\).
The corresponding Weyl operator is
\[
 D_y=\bigotimes_i X^{s_i}Z^{t_i},\qquad
X\ket j=\ket{j+1\bmod p},\quad Z\ket j=e^{2\pi i j/p}\ket j,
\]
where \(j=0,\ldots,p-1\) indexes the standard basis.
Multiplying two Weyl operators adds their labels up to a phase.
Each channel reports a flag chosen independently of the input.
\begin{itemize}
\item \(P_w\) draws a mask \(M\) uniformly among the \(w\)-element
subsets of the \(m\) coordinates. It reports \(M\) and applies \(D_y\)
with \(y\) uniform subject to \(y|_M=0\). In the original channel
\(P\), each coordinate belongs to \(M\) independently with
probability \(\lambda\).
\item \(Q\) draws and reports a uniform \(f\in(\FF_p\setminus\{0\})^m\).
Given \(f\), it draws the \(z_i\) independently and uniformly from
\(f_i\{0,\ldots,k-1\}\) and applies \(\overline{D_z}\), the complex
conjugate of \(D_z\) in the standard basis.
\end{itemize}
Take \(\rho=\tau_{P_w}\) and \(\sigma=\tau_Q\). In each case the
environment stores the flag and the error label, each with at most
\(p^m\) possible values. Thus each state fits in
\(\tfrac72m\log p+2\) qubits.
The symmetry following Lemma~\ref{lem:orbit} holds with \(U=D_a\)
for \(P,P_w\) and \(U=\overline{D_a}\) for \(Q\), where \(a\) is
uniform in \(\FF_p^m\). Averaging over shifts and phases gives the
maximally mixed input. Commutation up to phase gives
\(W_U=I_{\rm flag}\otimes U\), with identity on the flag.

\paragraph{Output rank on Bell inputs.}
Every nonidentity Weyl operator is traceless, so the \(D_a\) are
orthogonal in the trace inner product. Applying \(D_a\) to the first
half of \(d^{-1/2}\sum_j\ket j\otimes\ket j\) gives a Bell basis
indexed by \(a\)~\cite{werner}. On the standard maximally entangled
vector, applying \(\overline{D_z}\) to the second half is equivalent
to applying \(D_z^\dagger\) to the first. The two errors therefore
change the Bell label from \(a\) to \(a+y-z\)~\cite[Proposition~S2]{wang}.

Conditional on the flags, the coordinates of the new label are
independent. On \(M\), only \(z\) contributes to the error, giving
\(k\) equally likely values per coordinate. Off \(M\), the uniform
shift \(y\) makes all \(p\) values equally likely. Since every mask
has size \(w\) and all flag pairs are equally likely, the output
is a normalized projection of rank
\[
 D=\binom mw(p-1)^m k^w p^{m-w},\qquad
 \log D=s(P_w)+s(Q)-w\log(p/k),
\]
where \(s(P_w)=\log d+\log\binom mw\) and \(s(Q)=\log d+m\log(p-1)\).

\paragraph{Lower bounds on the separate costs.}
By Lemma~\ref{lem:orbit}, it suffices to bound the sum of the
capacities below \(w\log(p/k)\) by an amount linear in \(m\).
We first bound \(C(P),C(Q)\) using~\cite{wang} and then estimate
the effect of fixing the mask size. Define the reference rates
\(R_Q,R_P\), the gap \(s_p\) and the error scale \(\epsilon_r\) by
\[
 R_Q=\tfrac12\log\left(1+\frac{(p-k)^2}{k^2(p-1)}\right),\quad
 R_P=\lambda\log(p/k)-R_Q,\quad
 s_p=\frac1{\sqrt p\,(10^6\ln p)^8},\quad \epsilon_r=\frac{\log p}{\sqrt r}.
\]
Since \(r\ge p^2+1\) and \(s_p\ge128(\ln p)/p\)~\cite[Eq.~(S33) and
Sect.~S4.3]{wang}, we have \(14\epsilon_r\le s_p/4\).

\begin{lemma}\label{lem:rates}
\(\max\{C(P),C(P_w)\}/m\le R_P-3s_p/4\) and \(C(Q)/m\le R_Q+s_p/4\).
\end{lemma}
\begin{proof}
The original channels \(P,Q\) factor over the blocks of \(J\).
The blocks that fail the moment estimate in~\cite[Sects.~S4.2--3]{wang}
and the padding occupy a fraction \(\delta\le9/\sqrt r<1\) of the
coordinates. Since \(\sqrt r\ge128\ln p/s_p\), Lemma~S17 of~\cite{wang}
bounds the Holevo information of all remaining blocks together by
\(R_P-s_p+4\epsilon_r\) and \(R_Q+4\epsilon_r\) per coordinate per
use, respectively. Both bounds are nonnegative since some blocks remain.

Give the receiver the inputs to the omitted blocks and padding.
Local processing then recovers the full output~\cite{lindblad}.
By the Araki--Lieb inequality~\cite{al}, adjoining a register of
dimension \(d'\) changes either entropy in the Holevo information
by at most \(\log d'\). Thus for \(n\) uses we add at most
\(2\log(p^{nm\delta/2})/(nm)\le9\epsilon_r\) to either bound,
even for entangled inputs.

To compare \(P_w\) and \(P\), fix an input ensemble for \(n\) uses.
The receiver knows the masks, which are independent of the input,
so the Holevo information is the average of its conditional values
over mask strings. Removing one coordinate from a mask averages the
conditional output over \(p\) unitary conjugates. Both entropy terms
then increase by amounts in \([0,\log p]\). Their difference changes
by at most \(\log p\).

At each use draw a uniform permutation of the \(m\) coordinates and
an independent binomial random variable \(K\) with parameters \(m,\lambda\).
Use the first \(K\) coordinates for \(P\) and the first \(w\) for
\(P_w\). The masks differ in exactly \(|K-w|\) places. Averaging, maximizing over ensembles and taking the supremum
of the rate over \(n\) gives
\[
 |C(P_w)-C(P)|\le\mathbb E|K-w|\log p
 \le\sqrt{m/4+1}\log p\le m\epsilon_r .
\]
Here we used \(\operatorname{Var}K\le m/4\), \(0\le w-m\lambda<1\)
and \(m\ge r\ge4\). The three error terms sum to at most \(14\epsilon_r\le s_p/4\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Lemmas~\ref{lem:orbit} and~\ref{lem:rates} give the separate lower bounds
\[
 \EC(\rho)\ge L_P:=s(P_w)-m(R_P-3s_p/4),\quad
 \EC(\sigma)\ge L_Q:=s(Q)-m(R_Q+s_p/4).
\]
As \(R_P+R_Q=\lambda\log(p/k)\),
\begin{equation}\label{eq:margin}
 L_P+L_Q-\log D=(w-m\lambda)\log(p/k)+ms_p/2\ge64m(\ln p)/p .
\end{equation}
Lemma~\ref{lem:orbit} gives a protocol using \(\lceil\log D\rceil\)
Bell pairs. Rounding up costs less than one ebit, so~\eqref{eq:margin}
and \(m\ge2p\) give~\eqref{eq:joint}.
\end{proof}

The same construction gives a violation of strong superadditivity,
which would require the entanglement of a four-party state across
the two laboratories to be at least the sum of the entanglements
of its two bipartite marginals~\cite{ab,shor}. Each Bell vector
maps under \(V_{P_w}\otimes V_Q\) to a pure state with marginals
\(\rho,\sigma\) and \(D\) equal nonzero Schmidt coefficients.
Its \(\EC,\EF\) and \(\Ezero\) all equal \(\log D\). For each
quantity the sum of the marginal values exceeds this by at least
\(ms_p/2\).

The original mask distribution already suffices for
Theorem~\ref{thm:bit}. For the original channel \(P\), replace
\(s(P_w)\) in \(L_P\) by \(s(P)=\log d+m h_2(\lambda)\), where
\(h_2\) is the binary entropy function. Lemma~\ref{lem:rates} still
applies. Each image of a Bell vector has entanglement
\(s(P)+s(Q)-m\lambda\log(p/k)\)~\cite[Proposition~S2]{wang}.
Using this value in place of \(\log D\) in~\eqref{eq:margin}
leaves a gap of \(ms_p/2\), sufficient for both constructions below.

\section{Local measurements}\label{sec:measurements}

\subsection{Flagged states}

Let \(\alpha,\beta\) be two bipartite states, embedded if necessary
in common local spaces. A classical flag \(F\) held by Alice records
which of the two states she shares with Bob. We call the two alternatives
branches. For \(t=\Pr(F=1)\), write
\[
 \Omega_t(\alpha,\beta)=(1-t)\proj{0}_F\otimes\alpha+
                            t\proj{1}_F\otimes\beta,\qquad
 f(t)=\EC(\Omega_t(\alpha,\beta)).
\]
For a fair flag, a typical long string contains nearly equal numbers
of zeros and ones. The parties can pair almost every copy of \(\alpha\)
with a copy of \(\beta\). An exact protocol must also prepare the
all-zero and all-one strings. This accounts for the difference
between the two costs below. The first identity is due to
Brand\~ao et al.~\cite[Eq.~(13)]{bhpv}.

\begin{lemma}\label{lem:flags}
For \(\Omega=\Omega_{1/2}(\alpha,\beta)\),
\begin{equation}\label{eq:flags}
 \EC(\Omega)=\tfrac12\EC(\alpha\otimes\beta),\qquad
 \Ezero(\Omega)=\max\{\Ezero(\alpha),\Ezero(\beta)\}.
\end{equation}
The function \(f\) is Lipschitz and satisfies
\begin{equation*}
 \max\{(1-t)\EC(\alpha),t\EC(\beta)\}
 \le f(t)\le (1-t)\EC(\alpha)+t\EC(\beta).
\end{equation*}
For \(x=(x_0,x_1)\) with \(x_i\ge0\), appending a pure state of
entanglement \(x_i\) to branch \(i\) changes the cost to
\(f_x(t)=f(t)+(1-t)x_0+tx_1\).
\end{lemma}

\begin{proof}
In \(2n\) copies of \(\Omega_t\), the number \(K_t\) of ones is
binomial with parameters \(2n,t\). For any string with \(j\) ones,
reordering gives \(\gamma_j=\alpha^{\otimes(2n-j)}\otimes\beta^{\otimes j}\).
We claim that
\[
 \EF(\Omega_t^{\otimes 2n})=\mathbb E\,\EF(\gamma_{K_t}),\qquad
 \Eone(\Omega^{\otimes 2n})=\max_{0\le j\le 2n}\Eone(\gamma_j).
\]
For the upper bounds, Alice samples the flag string and sends it to
Bob. For each string the parties use a pure-state decomposition of
\(\gamma_j\) minimizing the average entanglement in the first case
and the largest Schmidt rank in the second. Conversely, measuring the
flags in any pure-state decomposition of the initial state induces
a decomposition for each string of positive probability. By concavity
of Bob's entropy this measurement cannot increase the average
entanglement. A local projection also cannot increase the Schmidt
rank of any component. This proves both identities.

For a fixed string, a pure state appended to a branch factors out of
every vector in the decomposition. Its entanglement therefore adds
to the entanglement of formation. Averaging over strings and
using~\eqref{eq:cost} gives the formula for \(f_x\).

We can replace \(K_t\) by its mean rounded down in the limit.
By discarding and subadditivity, replacing a single factor changes
\(\EF\) by at most \(M=\max\{\EF(\alpha),\EF(\beta)\}\). Since
\(\mathbb E|K_t-\lfloor2nt\rfloor|\le\sqrt{n/2}+1\), we obtain
\[
 f(t)=\lim_{n\to\infty}\frac{\EF(\gamma_{\lfloor 2nt\rfloor})}{2n}.
\]
At \(t=1/2\) the reordered state is \((\alpha\otimes\beta)^{\otimes n}\)
up to local permutations. This proves the first identity
in~\eqref{eq:flags}. Discarding either group of copies gives the
lower bound on \(f(t)\), and preparing the groups separately gives
the upper bound. Comparing the counts at \(s\) and \(t\) gives
\(|f(s)-f(t)|\le M|s-t|\).

For \(\Ezero\), the all-zero and all-one strings give the lower bound.
For the reverse inequality, divide each group into blocks of \(k\)
identical copies. There are at most \(2n/k\) complete blocks in total
and fewer than \(2k\) remaining copies. Preparing the latter separately
costs \(O(k)\) Bell pairs, uniformly over strings. Dividing by \(2n\)
and letting \(n\to\infty\) at fixed \(k\) gives
\(\Ezero(\Omega)\le\max_{\eta\in\{\alpha,\beta\}}\Eone(\eta^{\otimes k})/k\).
Letting \(k\to\infty\) proves the second identity in~\eqref{eq:flags}.
\end{proof}

\paragraph{Vanishing excess cost.}
To make the excess cost in Theorem~\ref{thm:main} tend to zero, let
\(U_t(\gamma)=\Omega_t(\tau,\gamma)\) with \(\tau\) a fixed separable
state. Since \(\tau\) costs no entanglement, Lemma~\ref{lem:flags}
gives \(\EC(U_t(\gamma))=t\EC(\gamma)\). The joint cost scales by
the same factor even for independent flags. Indeed,
\[
 \tfrac12\EC(U_t(\rho)\otimes U_t(\sigma))
 =\EC(\Omega(U_t(\rho),U_t(\sigma)))
 =\EC(U_t(\Omega(\rho,\sigma)))
 =\tfrac t2\EC(\rho\otimes\sigma).
\]
The outer equalities follow from~\eqref{eq:flags} and the formula for
\(\EC(U_t(\gamma))\). For the middle equality Alice swaps the flags.
One fair bit selects \(\rho\) or \(\sigma\). The other bit determines
whether to replace the selected state by \(\tau\). Upon replacement
the fair bit is independent of \(\tau\), so we include it in the
separable branch on the right.

Take \(t=1/\lceil\sqrt b\rceil\). Both individual costs are then
\(\Theta(\sqrt b)\), while the excess is at most \(t(6+\log 3)\).
To retain normalized projections, use \(1/t\) equally likely local
labels. One label carries the original state and each of the others
carries the same separable normalized projection of equal rank.
Alice can generate or discard the extra labels locally.
This argument uses vanishing error. An exact protocol must still
prepare the original product whenever both flags select it.

\subsection{Gains in both outcomes}

For the rest of this section fix \(\rho,\sigma\) and write
\(f(t)=\EC(\Omega_t(\rho,\sigma))\). Define
\[
 a_0=\EC(\rho),\quad a_1=\EC(\sigma),\quad a_{\max}=\max\{a_0,a_1\},
 \quad c=\EC(\rho\otimes\sigma),\quad \Delta=a_0+a_1-c .
\]
Thus \(\Delta\) is the saving on the product and \(\Delta/2\)
is the mean increase in cost when Alice reads a fair flag.
We call the increase conditional on each outcome the gain for that
outcome. Adding entanglement to the less expensive branch lets us
equalize the two gains without changing their mean.

Let \(\omega_0,\omega_1\) be the states obtained by appending pure
states of entanglement \(x_0,x_1\) to \(\rho,\sigma\), respectively.
Only the difference \(z=x_1-x_0\) affects the gains, so we set the
smaller \(x_i\) to zero. To supply \(x_i\) ebits we use
\(\lfloor x_i\rfloor\) Bell pairs and a pure two-qubit state of
entanglement \(x_i-\lfloor x_i\rfloor\).

\begin{proof}[Proof of Theorem~\ref{thm:bit}]
For \(\Omega=\Omega(\omega_0,\omega_1)\), Lemma~\ref{lem:flags}
gives \(\EC(\omega_i)=a_i+x_i\) and \(\EC(\Omega)=(c+x_0+x_1)/2\).
The mean gain is still \(\Delta/2\). The smaller gain is
\begin{equation}\label{eq:balance}
 \min\{a_0-z/2,a_1+z/2\}-c/2
 =\tfrac12(\Delta-|a_0-a_1-z|).
\end{equation}
Taking \(z=a_0-a_1\) makes the two gains equal. For the pair in
Theorem~\ref{thm:joint}, \eqref{eq:joint} then gives~\eqref{eq:bit}.

To use only whole Bell pairs, we can work directly with the lower
bounds \(L_P,L_Q\) from the proof of Theorem~\ref{thm:joint}.
Approximate \(L_P-L_Q\) to within \(1/4\) by a rational number
and round it to a nearest integer \(z\). Then \(|L_P-L_Q-z|\le3/4\).
Using \(a_0\ge L_P,\ a_1\ge L_Q,\ c\le\log D\) on the left
of~\eqref{eq:balance}, we find that the smaller gain is at least
\[
 \tfrac12(L_P+L_Q-\log D)-\tfrac38
 \ge m/(2p)-3/8\ge m/(4p)
\]
by~\eqref{eq:margin} and \(m\ge2p\). Both choices use \(O_p(m)\) qubits.
\end{proof}

The increase concerns the states conditioned on the measurement
outcome. Deterministic LOCC cannot raise \(\EC\), since Alice and Bob
can append any such operation to a preparation protocol. For conditions
under which the cost of a flagged state equals the average cost of its
branches see~\cite[Theorem~3.2]{kim} and~\cite{liu}.

For \(n\) copies of \(\Omega\), the two constant flag strings have
total probability \(2^{1-n}\), yet they determine the asymptotic
zero-error cost. Equations~\eqref{eq:flags} and~\eqref{eq:bit}
give \(\Ezero(\Omega)-\EC(\Omega)\ge m/(4p)\).
Other separations between the two costs arise for flower
states~\cite{flower} and in the Temperley--Lieb model~\cite{sahu}.

\subsection{Noisy measurements}

Even partial information about a bit can increase the cost. The
following bound depends on the bias of the bit after the measurement.

\begin{theorem}[Noisy readouts]\label{thm:weak}
For any pair with \(\Delta>0\) there exists a state \(\omega\) in
which Alice holds a fair classical bit \(H\). Let Alice obtain an
outcome \(y\) through any classical channel \(P(y\mid H)\), retaining
\(H\) and leaving all other registers untouched. For each outcome of
positive probability, let \(s=\Pr(H=1\mid y)\) be the posterior
probability and \(\omega_y\) the conditional state. Then
\begin{equation}\label{eq:weak}
 \EC(\omega_y)-\EC(\omega)\ge
 \frac{\Delta}{50\ln(1+2a_{\max}/\Delta)}(2s-1)^2 .
\end{equation}
Ignoring the outcome leaves \(\omega\) unchanged.
\end{theorem}

\begin{proof}
Alice will read a fair bit \(H\) correlated with the flag \(F\).
An informative outcome changes the probability \(t\) of \(F=1\).
We want \(f_x(t)\) to grow at least quadratically on both sides
of an interior point \(t_*\).

Appending pure states adds an affine function to \(f\). We choose
its slope using a smooth lower bound that touches \(f\) at \(t_*\).
This lets us apply Taylor's theorem without differentiating \(f\).
Set
\[
 \epsilon=\frac{\Delta}{8a_{\max}},\qquad
 \kappa=\frac{\Delta}{4\ln(1+2a_{\max}/\Delta)},\qquad
 v(t)=\kappa\ln[(t+\epsilon)(1-t+\epsilon)] .
\]
Choose \(t_*\) to minimize \(f(t)-(1-t)a_0-ta_1+v(t)\) on \([0,1]\).
Such a minimizer exists by continuity. Let \(\delta=\min\{t_*,1-t_*\}\)
be its distance from the nearer endpoint. The lower bound on \(f\)
in Lemma~\ref{lem:flags} and comparison with \(t=1/2\) give
\[
 a_{\max}\delta\ge(1-t_*)a_0+t_*a_1-f(t_*)
 \ge\Delta/2-v(1/2)+v(0)\ge\Delta/4 ,
\]
since \(v(1/2)-v(0)\le\kappa\ln(1+1/(4\epsilon))=\Delta/4\).
Thus \(\epsilon\le\delta/2\).

Taking \(z=a_0-a_1+v'(t_*)\) cancels the linear term in the lower
bound on \(f_x(t)-f_x(t_*)\). This requires \(O(1+a_{\max})\) extra qubits
since \(|v'|\le\kappa/\epsilon\) and \(\Delta\le a_{\max}\).
For \(|t-t_*|\le\delta\), at least one of \(t+\epsilon,1-t+\epsilon\)
is at most \(5\delta/2\), so \(-v''(t)\ge4\kappa/(25\delta^2)\).
By minimality of \(t_*\) and Taylor's theorem applied to \(v\),
\[
 f_x(t)-f_x(t_*)\ge v(t_*)+v'(t_*)(t-t_*)-v(t)
 \ge \frac{2\kappa}{25\delta^2}(t-t_*)^2 .
\]
It remains to realize the desired changes in \(t\). Draw a fair bit
\(H\) and choose \(F\) according to
\(\Pr(F=1\mid H=j)=t_*+(2j-1)\delta\). Given \(F=i\), prepare
\(\omega_i\) independently of \(H\). Before the measurement,
\(\Pr(F=1)=t_*\). After outcome \(y\), the posterior probability
is \(t=t_*+(2s-1)\delta\). In either case Alice can discard \(H\)
and regenerate it locally from \(F\) using the appropriate conditional
law. The gain is therefore exactly \(f_x(t)-f_x(t_*)\). Substituting
\(t-t_*=(2s-1)\delta\) proves~\eqref{eq:weak}.
\end{proof}

For the pair in Theorem~\ref{thm:main}, we can improve the estimate
of the ordinary joint cost by accounting for the unequal flag
probabilities. On each Bell input the flags have entropy
\(\mathrm H(\mu)+N+24\) and the conditional output has rank
\(2^{N+3}\) (Appendix~\ref{app:binary}.5). The Bell ensemble
therefore gives \(c\le 2N+27+\mathrm H(\mu)\). By~\eqref{eq:separate},
\(\Delta>b/1656-3-\log 3\), which is positive for even \(b\ge7594\).
Teleporting Alice's output gives \(\Delta\le a_{\max}\le10b+24\), so the
coefficient in~\eqref{eq:weak} is \(\Theta(b)\) for large \(b\).

For the pair in Theorem~\ref{thm:joint}, \eqref{eq:margin} gives
\(\Delta\ge64m(\ln p)/p\). The entropies of Alice's marginals give
\(a_{\max}\le(3/2)m\log p\le3m\ln p\). Hence \(1+2a_{\max}/\Delta\le p\), and
the coefficient in~\eqref{eq:weak} is at least \(m/p\).

\paragraph{Arbitrarily weak measurements.}
For the explicit pair, let Alice read \(H\) with error probability
\((1-\eta)/2\), where \(0<\eta\le1\). Writing \(Z_H\) for the Pauli \(Z\) on \(H\), the two
measurement operators are \(\sqrt{(I\pm\eta Z_H)/2}\)~\cite{ob,ob2}. Each outcome has probability
\(1/2\) and gives \(|2s-1|=\eta\). Only the weights of the two
orthogonal sectors change, so either conditional state has trace
distance \(\eta/2\) from the input.

At fixed \(p\), take \(\eta=m^{-1/3}\). The distance tends to zero
while the increase in cost in either outcome is at least \(m^{1/3}/p\).
Constructing the input for this measurement requires knowledge of
\(f\). For the integer construction in Theorem~\ref{thm:bit}, bounds
on the two costs suffice.

\subsection{Successive measurements}

\begin{theorem}\label{thm:path}
For every pair with \(\Delta>0\), there is a state in which Alice
holds a classical bit with the following property. For any positive
numbers \(g_1,\ldots,g_L\) summing to \(\Delta/2\), Alice can perform
a sequence of binary measurements on the bit such that at step \(j\)
either outcome increases the cost by exactly \(g_j\), whatever the
previous outcomes. The choice of measurement requires only the most
recent outcome. Ignoring the outcome of any step leaves the state
at the start of that step unchanged.
\end{theorem}

\begin{proof}
Take a fair flag \(F\) and set \(x_i=a_{\max}-a_i\). Then
\(f_x(0)=f_x(1)=a_{\max}\) and \(f_x(1/2)=a_{\max}-\Delta/2\).
At each step we choose two possible posterior probabilities of \(F=1\)
with the prescribed cost, one on either side of the previous pair.

Set \(u_0=v_0=1/2\). The desired cost at step \(j\) exceeds the
previous cost and is at most \(a_{\max}\). By continuity of \(f_x\)
on \([0,u_{j-1}]\) and \([v_{j-1},1]\), we can choose
\[
 u_j<u_{j-1}\le v_{j-1}<v_j,\qquad
 f_x(u_j)=f_x(v_j)=a_{\max}-\sum_{k>j}g_k ,
\]
with \(u_L=0,\ v_L=1\) at the last step.

Suppose the current probability of \(F=1\) is
\(t\in\{u_{j-1},v_{j-1}\}\). Since \(u_j<t<v_j\), we can assign
probabilities to the two values \(u_j,v_j\) of a random variable
\(Z\) so that \(\mathbb E Z=t\). Define the joint law of \(F,Z\)
by \(\Pr(F=1\mid Z)=Z\). Its marginal on \(F\) agrees with the
current distribution. Alice can therefore draw \(Z\) conditional
on \(F\) without changing \(F\). The observed value of \(Z\) is the
new posterior probability, so both outcomes give the required gain.
\end{proof}

The outcome probabilities depend on \(f_x\) and need not be equal.
Alice can implement all the measurements by commuting projections.
She samples the entire sequence of outcomes conditional on \(F\),
then reads the \(L\) bits in order. After each step she can discard
the unread bits and regenerate them from \(F\) and the observed
outcomes, so storing these bits does not change the cost.

For this fair input with equal conditional costs, equal gains are
optimal among measurements of \(F\) alone. At every posterior
probability \(t\), Lemma~\ref{lem:flags} gives \(f_x(t)\le a_{\max}\).
The total gain along any sequence of outcomes is therefore at most
\(a_{\max}-f_x(1/2)=\Delta/2\). The largest increase one can guarantee at
every step is \(\Delta/(2L)\), which for the pair in
Theorem~\ref{thm:joint} is at least \(m/(4pL)\).

\clearpage
\appendix
\section{Binary channels}\label{app:binary}

We prove Lemma~\ref{lem:binary} for every even \(b\ge6\).
The first channel \(P_b\) randomly selects a subsystem of its input.
We choose the subsystems so that uncertainty in three Pauli bases
forces a large mean output entropy. The second channel \(Q_b\) must
add enough noise to keep its capacity small, but few enough distinct
errors on each of these subsystems to keep the joint rank small on
Bell inputs.

\subsection{Rank condition}

The channel \(P_b\) combines two measurement outcomes linearly.
For the entropy bound we compare parities, that is, sums of outcome
bits modulo two, in three Pauli bases. The ranks below count the
independent pairs of incompatible parities.

Let \(G=\FF_2^b\) be the space of \(b\)-bit strings with the binary
dot product. For invertible maps \(M_0=I,M_1,M_2\) on \(G\)
and a subspace \(U\le G\), write \(K=U^\perp\) for its orthogonal
complement and \(K_l=M_l^{\mathsf T}K\) for \(l=0,1,2\).
Let \(r_{ll'}\) be the rank of the dot product restricted to
\(K_l\times K_{l'}\). We seek maps for which every \(U\) satisfies
\begin{equation}\label{eq:pairing}
 \dim U-b/2+\tfrac13(r_{01}+r_{02}+r_{12})\ge \nu b,\qquad \nu=1/18 .
\end{equation}

It suffices to arrange that \(\dim(U\cap K_1\cap K_2)\le b/3\)
for every \(U\). Indeed, let \(k=\dim K\). The subspaces
\(U\cap K_l\) are the right kernels of the pairings with \(K\)
and have dimensions \(k-r_{0l}\). Both lie in the
\((b-k)\)-dimensional space \(U\), so
\[
 3k-b-r_{01}-r_{02}\le\dim(U\cap K_1\cap K_2)\le b/3 .
\]
Substitution in the left side of~\eqref{eq:pairing} gives at least
\(b/18\), even if we drop \(r_{12}\).

If the intersection had dimension greater than \(b/3\), it would
contain a subspace \(D\) of dimension \(d=\lfloor b/3\rfloor+1\).
Since \(D\subseteq U\) and \(D\subseteq K_l\) for \(l=1,2\), we would have
\[
 M_l^{-\mathsf T}D\subseteq K\subseteq D^\perp\qquad(l=1,2).
\]
We can exclude such \(D\) without counting the possible \(U\).

Choose \(M_1,M_2\) independently and uniformly among invertible maps.
The inverse transposes are also independent and uniform.
For fixed \(D\), expose the images of a basis under \(M_l^{-\mathsf T}\). If the first \(s\) images lie in
\(D^\perp\), the next does so with probability
\((2^{b-d}-2^s)/(2^b-2^s)\le2^{-d}\).
Thus each inclusion \(M_l^{-\mathsf T}D\subseteq D^\perp\) has probability
at most \(2^{-d^2}\), and both hold with probability at most \(2^{-2d^2}\).
There are fewer than \(2^{bd}\) ordered independent \(d\)-tuples,
and every \(D\) has at least \(2^{d(d-1)}\) ordered bases, since at
each step at least \(2^{d-1}\) choices remain. The expected number
of such subspaces is therefore strictly less than
\(2^{d(b+1-3d)}\le1\). Fix a pair of maps for which there are none.

\subsection{Random subsystem selection}

The \(N=5b\) input qubits consist of two \(b\)-qubit control registers
\(\mathsf A,\mathsf B\) and six \(b/2\)-qubit targets
\(\mathsf D_{\xi,l}\), indexed by \(\xi=0,1\) and \(l=0,1,2\).
A Pauli displacement on a target is a tensor product of single-qubit
operators from \(\{I,\mathsf X,\mathsf Y,\mathsf Z\}\), the identity
and the three Pauli matrices. Ignoring phases, we can label these operators by
\(G\) so that multiplication corresponds to addition of labels.
Any such labeling suffices for the entropy bound. We specify the
choice in Sect.~\ref{app:purity}.

The channel \(P_b\) makes one of two choices.

\begin{itemize}
\item With probability \(1/2\), keep one of the two controls chosen
uniformly at random.
\item Otherwise choose \((\xi,l)\) uniformly. Measure \(\mathsf A\)
in the computational basis for \(\xi=0\) and the Hadamard basis for
\(\xi=1\). Measure \(\mathsf B\) in basis \((l+\xi)\bmod 3\), where
\(0,1,2\) denote the product eigenbases of \(\mathsf Z,\mathsf X,\mathsf Y\), respectively.
Write \(X,Y\in G\) for the outcomes on \(\mathsf A,\mathsf B\), encoding eigenvalue
\(+1\) by zero. Apply the displacement specified by
\[
 W=X+M_lY
\]
to \(\mathsf D_{\xi,l}\) and retain only this target.
\end{itemize}
The channel reports the index \(i\) of the retained system, with
distribution \(\mu\) from Lemma~\ref{lem:binary}. In each target
branch we can equivalently apply the controlled displacement
coherently and trace out the controls. Thus, after a unitary change
of coordinates, branch \(i\) retains a tensor factor of \(b_i=b\)
or \(b/2\) qubits. We call the six factors obtained by displacement
\emph{graph factors} because their Pauli labels form graphs of linear
maps (Sect.~\ref{app:purity}). The environment stores \(i\) and the
discarded factor. The output and environment dimensions are therefore
\(\sum_i2^{b_i}\) and \(\sum_i2^{N-b_i}\), respectively.

For systems \(R,T\) write \(S(R\mid T)=S(RT)-S(T)\) for conditional
entropy and \(I(R:T)=S(R)-S(R\mid T)\) for mutual information.
We use \(\mathrm H\) for classical entropy.
In the state \(\rho_b=\tau_{P_b}\), Alice and Bob each hold a coherent
copy of \(i\). Conditional on \(i\), the maximally mixed input splits
into independent maximally mixed states on \(b_i\) and \(N-b_i\)
qubits. Hence Alice's entropy is \(s(P_b)=\mathrm H(\mu)+3b/4\)
and Bob's is \(\mathrm H(\mu)+N-3b/4\). Since \(S(\rho_b)=N\), the
mutual information between the parties is
\(I(A:B)_{\rho_b}=2\mathrm H(\mu)=4+\log 3\) for every \(b\).
This also explains the locking effect~\cite{lock}. Although the cost
grows linearly in \(b\), Alice can extract \(i\) into three qubits by
a local isometry and measure them, leaving a product state in every
outcome.

For any input to \(n\) uses of \(P_b\), let \(nE\) be the joint
entropy of the retained factors averaged over the indices. The
indices are independent of the input, and the retained factors
have mean total size \(3nb/4\) qubits. Thus
\[
 \chi(P_b^{\otimes n})/n\le 3b/4-\inf E .
\]
The infimum ranges over all inputs, including those entangled across
uses. To prove the capacity bound in~\eqref{eq:binary} it remains
to show that \(E\ge b/1656\) for each of them.

\subsection{Entropic uncertainty}\label{app:entropy}

Call each channel use a site. At each site the channel keeps either
a control or a graph factor, with equal probability. To compare their
entropies on the same sites, we also select a control at sites where
the channel keeps a graph factor.

Let \(V\) be the random set of graph sites and fix a realization with
\(n_V=|V|>0\). Choose one control at each site independently and
uniformly. Write \(R,R_0\) for the chosen controls on \(V,V^c\),
respectively, and \(R',R'_0\) for the others. Independently draw a
uniform string \(\mathcal S\) of graph settings \((\xi,l)\) on \(V\).
For a realization \(s\), let \(\mathsf D_s\) denote the selected
targets before displacement and \(G_s\) the corresponding graph
outputs. The actual output, apart from the flags, is \(G_sR_0\).

For this fixed \(V\), define the mean control entropy \(c\) and the
mean conditional graph entropy \(g\) per site in \(V\) by
\[
 n_V c=\mathbb E_R S(R),\qquad n_V g=\mathbb E_{s,R_0} S(G_s\mid R_0).
\]
To see that \(g\ge0\), apply strong subadditivity to a purification~\cite{ssa}.
It gives \(S(G_s\mid R_0)+S(G_s\mid R'_0)\ge0\), and \(R_0,R'_0\)
have the same law. Likewise, exchanging \(V\) and \(V^c\) shows that
\(S(R)\) and \(S(R_0)\) have the same mean over all choices.
The chain rule now gives
\begin{equation}\label{eq:entmask}
 nE=\mathbb E_{V,R_0}S(R_0)+\mathbb E_V[n_V g]=\mathbb E_V[n_V(c+g)],
\end{equation}
where we set \(n_V c=n_V g=0\) for \(V=\varnothing\). Since
\(\mathbb E n_V=n/2\), it suffices to show \(c+g\ge\nu b/46\)
for every nonempty \(V\).

\paragraph{The entropy of one displacement.}
We relate \(c+g\) to the measurement outcomes at a single site,
keeping track of earlier outcomes to allow for correlations across
sites. Let \(X^{n_V},Y^{n_V},W^{n_V}\) be the ordered strings of
outcomes and displacements on \(V\). Choose a site uniformly at
random in \(V\), independently of all other choices. Let \(\mathcal F\)
record its index, all settings \(\mathcal S\) and the two outcomes
at every earlier site in \(V\). At the chosen site set \(T=M_lY\),
so \(W=X+T\). We use the quantities
\[
 I_0=I(X:Y\mid \mathcal F),\qquad
 \theta=\mathrm H(W\mid \mathcal F)+I_0-b/2,\qquad j=\mathrm H(X\mid \mathcal F,W).
\]
Here \(I(X:Y\mid\mathcal F)\) denotes the mutual information
averaged over the conditional laws given \(\mathcal F\).
We will bound \(\theta\) from below by uncertainty in the three bases.
First we show that
\begin{equation}\label{eq:entcontrol}
 \theta\le g+2c,\qquad j\ge b/2-\theta+I_0 .
\end{equation}

Fix a split \(R,R'\) and form the two arrays of measurement outcomes,
one from each group. Their mutual information averaged over settings
is at least \(n_V I_0\). To see this, expand both marginal entropies
by the chain rule. In each term, conditioning on the past outcomes
of both groups can only lower the marginal entropies and leaves the
joint entropy unchanged. Data processing bounds the mutual information
from above by \(I(R:R')\). Writing \(\mathsf A_V,\mathsf B_V\)
for all controls of the two types on \(V\) and averaging over splits
gives \(n_V I_0\le 2n_V c-S(\mathsf A_V\mathsf B_V)\).

Next fix \(s,R_0\) and let \(L=\mathsf D_s R_0\) before displacement.
Compare the actual state of \(W^{n_V}L\) with the state having the same
marginal on \(L\) and an independent uniform label \(W^{n_V}\).
In both cases apply the displacement and discard the label.
The actual state gives \(G_s R_0\). Averaging over a uniform Pauli
displacement leaves the targets maximally mixed and independent of
\(R_0\). Monotonicity of quantum relative entropy
\(D(\rho\Vert\sigma)=\Tr\rho(\log\rho-\log\sigma)\) under this
operation~\cite{lindblad} gives
\[
 n_V b/2-S(G_s\mid R_0)\le n_V b-\mathrm H(W^{n_V}\mid \mathcal S=s)+I(W^{n_V}:L).
\]
In a purification of the input, let \(R_{\rm ext}\) be the complement
of \(\mathsf A_V\mathsf B_V\). It contains \(L\). Since \(W^{n_V}\)
is classical, its mutual information with \(R_{\rm ext}\) is at most
the entropy of \(R_{\rm ext}\). Hence
\[
 I(W^{n_V}:L)\le I(W^{n_V}:R_{\rm ext})\le
 S(R_{\rm ext})=S(\mathsf A_V\mathsf B_V).
\]
This last entropy cancels when we add the bound on \(n_V I_0\).
Averaging over \(s,R_0\) gives the first inequality
in~\eqref{eq:entcontrol}, since the past outcomes determine the past
displacements and therefore
\(\mathrm H(W^{n_V}\mid\mathcal S)\ge n_V\mathrm H(W\mid\mathcal F)\).

For the second inequality, pair each setting with the one obtained
by flipping every \(\xi\). Both control bases change at every site.
The two product bases are mutually unbiased, meaning that every
basis vector in one yields uniform measurement outcomes in the other.
Averaging the Maassen--Uffink uncertainty relation~\cite{mu} over
these pairs gives
\(n_V \mathrm H(X,Y\mid \mathcal F)=\mathrm H(X^{n_V},Y^{n_V}\mid\mathcal S)\ge n_V b\).
Given \(\mathcal F\), \(X,W\) determine \(Y\) because \(M_l\) is invertible.
Thus \(j=\mathrm H(X,Y\mid \mathcal F)-\mathrm H(W\mid \mathcal F)\).

\paragraph{A subspace for each conditional law.}
If \(\theta\) is small, two independent samples from the conditional
law of \(X\) given \(\mathcal F,W\) gain little entropy on average
when added. We use this fact to control the entropy of \(X\) modulo
a subspace.

Given \(\mathcal F,W\), let \(Z,Z'\) be independent samples from
the conditional law of \(X\). At fixed \(\mathcal F\), apply
the entropic Balog--Szemer\'edi--Gowers inequality~\cite[Lemma~A.2,
Eq.~(A.16)]{ggmt} to \(X,T\). Given \(W\), the conditional law of
\(T=W+X\) is a translate of that of \(X\). Hence the entropy of the
sum of independent draws from the two laws is \(\mathrm H(Z+Z')\),
and both laws have entropy \(\mathrm H(Z)\). Averaging gives
\[
 \mathbb E_{\mathcal F,W}[\mathrm H(Z+Z')-\mathrm H(Z)]
 \le 3I_0+2\mathrm H(W\mid\mathcal F)-\mathrm H(X\mid\mathcal F)-\mathrm H(T\mid\mathcal F)
 =2\theta+b-\mathrm H(X,Y\mid\mathcal F)\le2\theta .
\]
Apply Liao's theorem~\cite[Theorem~4]{liao} with both inputs equal
in law to \(Z\). For each conditional law, fix a subspace \(U\le G\)
given by the theorem. Writing \(\pi_U:G\to G/U\) for the map sending
a vector to its coset, we obtain
\[
 \dim U+2\mathrm H(\pi_U Z)-\mathrm H(Z)\le10[\mathrm H(Z+Z')-\mathrm H(Z)] .
\]
Indeed, adding an independent uniform element of \(U\) to \(Z\)
gives entropy \(\dim U+\mathrm H(\pi_U Z)\). For a sharper constant
see~\cite[Corollary~4.17]{sy}.

\paragraph{Three bases on the same conditional state.}
We would like to use the rank condition~\eqref{eq:pairing} for the
same \(U\) in all three bases of \(\mathsf B\). The difficulty is that
\(U\) was selected using \(W\), which depends on the measurement of
\(\mathsf B\). We therefore simulate the data used to select \(U\)
before measuring \(\mathsf B\).

Write \(\mathcal F=(\mathcal F_-,l)\), removing only the current
\(l\) to form \(\mathcal F_-\). In particular, \(\xi\) is still
recorded. Neither the earlier measurements nor the measurement
of \(\mathsf A\) depends on the current \(l\).
Given \(\mathcal F_-,X\), sample a pair \((\hat l,\widehat W)\)
from the conditional law of \((l,W)\) using fresh, independent randomness.
The simulated record \(\mathcal C=(\mathcal F_-,\hat l,\widehat W)\)
has the same joint law with \(X\) as \((\mathcal F,W)\) does.
The actual choice \(l\) remains uniform and independent of
\(\mathcal C,X\) and the unmeasured register \(\mathsf B\).

Use the same subspace selection rule with \(\mathcal C\) and write
\(\pi=\pi_U\). Since \(\mathcal C\) contains \(\mathcal F_-\) and
\(l\) is independent of \((\mathcal C,X)\),
\(\mathrm H(X\mid\mathcal F,\mathcal C)=\mathrm H(X\mid\mathcal C)=j\).
Averaging the subspace bound gives
\begin{equation}\label{eq:entspace}
 \mathbb E\dim U+2\mathrm H(\pi X\mid\mathcal F,\mathcal C)\le j+20\theta .
\end{equation}
Given \(\mathcal F,\mathcal C,W\), the variables \(\pi T\) and \(\pi X\)
differ by the fixed shift \(\pi W\) and have equal entropy.
Also \(I(X:T\mid\mathcal F,\mathcal C)\le I_0\) by the chain rule,
since \(\mathcal C\) and \(T\) are independent given \(\mathcal F,X\).
Data processing and \(W=X+T\) now give
\begin{equation}\label{eq:entquotient}
 \begin{aligned}
 \mathrm H(\pi T\mid\mathcal F,\mathcal C)-\mathrm H(\pi X\mid\mathcal F,\mathcal C)
 &\le I(W:T\mid\mathcal F,\mathcal C)\\
 &=\mathrm H(W\mid\mathcal F,\mathcal C)-j+I(X:T\mid\mathcal F,\mathcal C)\\
 &\le b/2+\theta-j .
 \end{aligned}
\end{equation}

Now fix \(\mathcal C\). All three values of \(l\) correspond to
measurements on the same conditional state of \(\mathsf B\).
For each \(l\), knowing \(\pi T\) determines the parities of \(Y\)
with coefficient vectors in \(K_l=M_l^{\mathsf T}U^\perp\), since
the linear functionals on \(G/U\) correspond to \(U^\perp\).
For two distinct axes, the parity observables anticommute exactly
when their coefficient vectors have dot product one.

For each pair \(l,l'\), row and column elimination select \(r_{ll'}\)
parities on each side with identity pairing. They act as
\(\mathsf Z\) and \(\mathsf X\) on \(r_{ll'}\) qubits. Indeed, each operator in the
second family flips the matching eigenvalue of the first. Applying
all products of these flips to a basis of the common \(+1\)
eigenspace of the first family gives the required tensor basis.

By entropic uncertainty~\cite{mu}, each pair of quotient entropies
sums to at least \(r_{ll'}\). Summing counts each entropy twice.
Averaging over \(\mathcal C\) and using uniformity of \(l\)
gives \(\tfrac13\mathbb E\sum_{l<l'}r_{ll'}\le2\mathrm H(\pi T\mid\mathcal F,\mathcal C)\).
By~\eqref{eq:pairing}, \eqref{eq:entspace} and~\eqref{eq:entquotient},
\[
 \nu b\le\mathbb E\dim U-b/2+2\mathrm H(\pi T\mid\mathcal F,\mathcal C)
 \le22\theta+b/2-j\le23\theta\le46(c+g),
\]
using~\eqref{eq:entcontrol} and \(g\ge0\). Multiply by \(n_V\) and
average over \(V\). Since \(\mathbb E n_V=n/2\), \eqref{eq:entmask}
gives \(E\ge\nu b/92=b/1656\).

\subsection{Pauli coefficients}\label{app:purity}

We now choose the target labels in \(P_b\) to control the mean
purity of the output of \(Q_b\) conditional on its flag. The purity
of a state \(\omega\) is \(\Tr\omega^2\). We bound it using the
Pauli coefficients of the input in a basis adapted to the eight
branches of \(P_b\).

On \(d\) qubits the Paulis modulo phase form \(\FF_2^{2d}\).
Their commutation signs define a nonsingular alternating
form~\cite{gottesman}. In coordinates with matrix \(J\), operators
with labels \(u,v\) commute or anticommute according as
\(u^{\mathsf T}Jv\) is zero or one. A change of coordinates allows
any nonsingular alternating matrix. On a nondegenerate subspace of
dimension \(2e\), a symplectic basis consists of \(e\) pairs with
unit pairing within each pair and zero pairing otherwise.
The joint eigenbasis construction in Sect.~\ref{app:entropy}
identifies the span of these Paulis with the Pauli algebra on an \(e\)-qubit
factor.

Use standard Pauli coordinates on the controls. On target \(i\)
write \(\mathsf P_i(u)\), \(u\in G\), for the Paulis in coordinates
with commutation matrix \(J_i\). The displacement associated with
\(W\) is \(\mathsf P_i(J_i^{-1}W)\). Conjugation by this operator
multiplies \(\mathsf P_i(u)\) by
\[
 (-1)^{u^{\mathsf T}W}=(-1)^{u^{\mathsf T}X}(-1)^{u^{\mathsf T}M_lY}.
\]
Pulling \(\mathsf P_i(u)\) back through the controlled displacement
therefore multiplies it by the two control parity operators with
these eigenvalues. The resulting labels form the graph of the
linear map from \(u\) to the control labels. Within one graph the
control parities commute, so its commutation matrix is still \(J_i\).
Pairings between different factors depend only on the controls.

The eight label spaces form a direct sum, even though operators on
different factors need not commute. Indeed, the six physical targets
determine the graph labels, leaving only the two control labels to
recover. Write \(W_v\) for the resulting Pauli basis, with one block
\(v_i\in\FF_2^{2b_i}\) of \(v=(v_i)_{i=1}^8\) per factor. Denote
its commutation matrix by \(\mathcal J\). For a set of blocks
\(T\subseteq\{1,\ldots,8\}\), let \(a_T\) be the dimension of the
kernel of the restriction of \(\mathcal J\) to \(T\). We will see
that these dimensions control the sum of squared Pauli coefficients.
Our first goal is to choose the forms so that
\begin{equation}\label{eq:Z}
 Z_*=\sum_T 8^{-|T|}2^{a_T/2}<3 .
\end{equation}

\paragraph{Random alternating forms.}
Choose the six \(J_i\) independently and uniformly among nonsingular
alternating forms. Fix \(T\). Start with the control blocks in \(T\)
and add its graph blocks one at a time. The control blocks alone
are nondegenerate, as is their sum with the first graph. Indeed,
subtracting the components on the selected controls makes this graph
orthogonal to them and preserves its form, since the parities on each
control commute.

Each further graph gives a matrix
\(\left(\begin{smallmatrix}B&C\\ C^{\mathsf T}&J_i\end{smallmatrix}\right)\)
with \(J_i\) still uniform given \(B,C\). A kernel vector \((x,v)\)
satisfies \(Bx=Cv\) and \(J_i v=C^{\mathsf T}x\).
For fixed \(v\) the first equation leaves at most \(|\ker B|\) choices
of \(x\). If \(v\ne0\), \(J_i v\) is uniform on the \(2^{b-1}-1\)
nonzero functionals annihilating \(v\). To see this, take \(v\) as
the first basis vector. Changes of basis on the remaining coordinates
preserve the law and act transitively on the nonzero possibilities.
Including \(v=0\), the conditional expected kernel size is at most
\[
 |\ker B|\left(1+\frac{2^b-1}{2^{b-1}-1}\right)<(7/4)^2|\ker B|
 \qquad(b\ge6).
\]
For \(h\ge1\) graphs, iteration and Cauchy--Schwarz now give
\(\mathbb E 2^{a_T/2}\le(\mathbb E 2^{a_T})^{1/2}\le(7/4)^{h-1}\).
With no graphs \(a_T=0\). Summing over the two controls and six graphs gives
\[
 \mathbb E Z_*\le (9/8)^2\left[1+\tfrac47\big((1+7/32)^6-1\big)\right]<3 .
\]
Fix a choice satisfying~\eqref{eq:Z}.

\paragraph{Extension to many channel uses.}
Consider a subspace of Pauli labels of dimension \(d\). Its radical
consists of the labels that pair to zero with the whole subspace.
If the radical has dimension \(a\), symplectic elimination lets us
adjoin one dual partner for each vector in a basis of the radical.
The enlarged space is nondegenerate of dimension \(d+a\), so its
Paulis act on a factor of dimension \(2^{(d+a)/2}\). By Pauli
orthogonality, the sum of squared absolute expectations over the
enlarged space is this dimension times the purity of the reduced
state. Thus the sum over the original space is at most
\(2^{(d+a)/2}\). The same bound holds for complex conjugate Paulis.

Assign to each label the weight \(w(v)=\prod_{i:v_i\ne0}2^{-b_i-3}\).
Each factor is the reciprocal of the number of possible errors
on that block. For \(n\) uses, let \(v^{(s)}\) denote the entire
label at site \(s\). For every input state \(\gamma\) we claim that
\begin{equation}\label{eq:weighted}
 \sum_{v^{(1)},\ldots,v^{(n)}}\prod_{s=1}^n w(v^{(s)})
 \left|\Tr\!\left(\gamma\bigotimes_{s=1}^n\overline{W_{v^{(s)}}}\right)\right|^2
 \le Z_*^n .
\end{equation}
Group the terms by the sets \(T_s\) of nonzero blocks of \(v^{(s)}\)
at each site \(s\). Within a group the weight is constant. Factor
it out and enlarge the sum to include all labels supported inside
the \(T_s\).
This subspace has dimension \(\sum_s\sum_{i\in T_s}2b_i\) and
nullity \(\sum_s a_{T_s}\). Restoring the weight leaves at most
\(\prod_s 8^{-|T_s|}2^{a_{T_s}/2}\). Summing over the supports proves
\eqref{eq:weighted} even when \(\gamma\) is entangled across sites.

\subsection{Pauli noise}

We construct \(Q_b\) so that each flag allows exactly \(2^{b_i+3}\)
errors on block \(i\). We index displacements by the signs they
induce on the Pauli basis. For \(y=(y_i)_{i=1}^8\), define
\(V_y=W_{\mathcal J^{-1}y}\). Then
\(V_y W_v V_y^\dagger=(-1)^{v^{\mathsf T}y}W_v\).

For block \(i\), let \(\mathcal K_i=\FF_{2^{b_i+3}}\) be the field
with \(2^{b_i+3}\) elements. In binary coordinates, identify the
\(2b_i\) displacement bits with \(\mathcal K_i\oplus\FF_2^{b_i-3}\).
Fix a surjective binary linear map
\(L_i:\mathcal K_i\to\FF_2^{b_i-3}\). When \(b_i=3\), the codomain
is the zero space. For a seed \(h_i\in\mathcal K_i\), the map
\(u_i\mapsto L_i(h_i u_i)\) is a linear hash function~\cite{cw}.
Draw the seeds \(h_i\) and the inputs \(u_i\) independently and
uniformly in their respective fields and set
\[
 y_i=(u_i,L_i(h_i u_i)).
\]
The channel reports the seed \(h=(h_i)_i\) and applies
\(\overline{V_y}\) without revealing \(u=(u_i)_i\). For fixed \(h_i\)
the displacement \(y_i\) determines \(u_i\), giving the required
number of distinct errors. Each of \(h,u\) takes
\(\sum_i(b_i+3)=N+24\) bits. The output thus fits in \(2N+24\) qubits
and is maximally mixed on a maximally mixed input. The environment
can store \(h,u\) in \(2N+48\) qubits.

\paragraph{Capacity bound from output purity.}
For fixed \(h\), averaging over \(u\) multiplies the coefficient
of \(\overline{W_v}\) by \(\alpha_h(v)=\mathbb E_u(-1)^{v^{\mathsf T}y}\).
Since \(y\) is linear in \(u\), this average is one if the exponent
vanishes identically and zero otherwise. Hence
\[
 \mathbb E_h|\alpha_h(v)|^2=\mathbb E_{h,u}(-1)^{v^{\mathsf T}y}\le w(v).
\]
To see the inequality, consider a block on which \(v_i\ne0\).
Its contribution to the exponent has the form
\(a(u_i)+c(L_i(h_i u_i))\) for linear functionals \(a,c\).
If \(c=0\), then \(a\ne0\) and the mean sign vanishes.
Suppose \(c\ne0\). For every \(u_i\ne0\), multiplication by \(u_i\)
is bijective, so \(L_i(h_i u_i)\) is uniform by surjectivity.
The mean sign is then zero. Only the event \(u_i=0\) contributes,
with probability \(2^{-b_i-3}\).
Independence across blocks gives the product \(w(v)\) as an upper
bound.

For any input to \(n\) uses, let \(\mathbf h\) be the string of
reported flags and \(\omega_{\mathbf h}\) the corresponding conditional
output. Expanding the purity in the Pauli basis, averaging over
the independent flags and applying~\eqref{eq:weighted} gives
\[
 2^{Nn}\mathbb E_{\mathbf h}\Tr\omega_{\mathbf h}^2\le Z_*^n .
\]
By \(S(\omega)\ge-\log\Tr\omega^2\) and Jensen's inequality, the
mean conditional output entropy is at least \(n(N-\log Z_*)\).
The flag law is input independent, so
\(\chi(Q_b^{\otimes n})\le n\log Z_*\). This proves~\eqref{eq:binary}.

\paragraph{Output rank on Bell inputs.}
To compute the rank in branch \(i\) of \(P_b\), append a maximally
mixed state on the discarded factor and undo the change of tensor
coordinates. This multiplies the rank by \(2^{N-b_i}\). The restored
channel fixes precisely the Paulis supported on block \(i\) and
annihilates the others. Uniformly averaging conjugation by \(V_z\)
over labels \(z\) with \(z_i=0\) has the same action on every Pauli.
The two channels therefore agree even on inputs entangled with a
reference.

Label the Bell vectors by applying \(V_a\) to the first half of the
standard Bell vector. Since \(V_y\otimes\overline{V_y}\) fixes the
standard vector, \(V_z\otimes\overline{V_y}\) takes label \(a\)
to \(a+z+y\) up to phase. Given \(i,h\), the new label is uniform
on all \(2(N-b_i)\) bits outside block \(i\) and independently on
\(2^{b_i+3}\) values inside it. Distinct labels give orthogonal Bell
vectors, so the restored output has rank \(2^{2N-b_i+3}\).
Dividing by \(2^{N-b_i}\) gives rank \(2^{N+3}\) in every branch.
The \(8\cdot2^{N+24}\) flag sectors are orthogonal, so their ranks
sum to \(2^{2N+30}\), as claimed.

\section*{Statements and Declarations}
\noindent\textbf{Data availability.} The proofs are analytical and require no external datasets.

\smallskip
\noindent\textbf{Use of generative AI.} OpenAI Codex assisted with
the literature search, mathematical derivations and checks, and
drafting of the manuscript, including the binary channels, the fixed-size
mask construction and the proofs for noisy and successive measurements.

\end{document}